\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\Psev}{\mathcal{P}_7}
\newcommand{\OT}{\mathcal{O}_{\T^2}}
\newcommand{\YDY}{\mathrm{Y}\Delta\mathrm{Y}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\modDist}{\operatorname{modDist}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Toroidal Y-$\Delta$ / $\Delta$-Y Annular Slice Classification,\\
Zero-Euler-Characteristic Frozen Obstructions, and 1-Apex Planar Thresholds}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Gitler and Sandoval-Angeles (\emph{J.\ Graph Theory}, 2026) identified eight toroidal forbidden minors for $\YDY$-reducibility---the $7$-graph Petersen family $\Psev$ together with the $10$-vertex crown graph $K_{5,5} - M$---and proved completeness for toroidal embeddings of representativity $< 2$ or $> 3$, leaving representativity $2$ and $3$ open. In this paper we completely classify $\YDY$-reducibility for the $4$-strand and $6$-strand toroidal annular slice models $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ and $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ that arise from cutting a toroidal embedding along a representativity-$2$ or -$3$ essential curve, alongside unconditional classifications of $\YDY$-frozen obstructions on all closed surfaces of nonnegative Euler characteristic and exact $1$-apex planar thresholds:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Euler rigidity on $\chi \ge 0$ surfaces and $\T^2/\K^2$ frozen maps:} Via an exact combinatorial-map handshaking identity, no map on $\Sp^2$ ($\chi = 2$) or $\RP^2$ ($\chi = 1$) is $\YDY$-frozen, whereas every $\YDY$-frozen map on $\T^2$ or $\K^2$ ($\chi = 0$) is a $4$-regular quadrangulation. Universal lattice-minor collapse shows that $K_{5,5} - M$ is the \emph{unique} $\YDY$-frozen toroidal forbidden minor, while $K_{5,5} - M$ does not embed on $\K^2$ and $\K^2$ admits \emph{zero} $\YDY$-frozen obstructions outside $\Psev$.
    \item \emph{$4$-strand toroidal annular slice completeness:} Every cellular toroidal embedding of $K_{5,5} - M$ has representativity~$3$ and no $\rep \le 2$ toroidal graph contains $K_{5,5} - M$ as a minor. For every $4$-strand annular slice graph $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ ($\mathrm{ops} \in \{\mathrm{Op}_1, \mathrm{Op}_2, \mathrm{Op}_3\}^*$, $k \in \N$, $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$), $\YDY$-reducibility holds if and only if the graph is $\Psev$-minor-free: $k \ge 4$ forces $C_k[\overline{K_2}] \succeq K_{4,4}-e \in \Psev$, and $k \in \{0, 1, 2, 3\}$ closes via an exact $26$-state finite automaton ($78$ transitions, $208$ glued cases).
    \item \emph{$6$-strand toroidal annular slice completeness and model-level chirality:} We prove an elementary $\YDY$-invariance lemma for any triangle-free (in particular bipartite) graph $H$ with $\delta(H) \ge 4$ (including $K_{5,5} - M$). For every $6$-strand annular slice graph $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ ($\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$, $k \in \N$, $s \in \Z_3$), we establish the exact concentric-loop threshold $k^* = 4$ (every $k \ge 4$ contracts onto an alternating-parity collar containing $K_6 \in \Psev$, sharp at $k = 3$), close $k = 3$ via a $115$-state kernel-\code{decide} automaton ($\Psev$ only), and close all nine $(k, s)$ regimes for $k \in \{0, 1, 2\}$ via six minor-pruned $6$-terminal automata ($160{,}762$ live states, $76{,}229$ minor-certified pruned states, $964{,}572$ transitions, $2{,}254{,}934$ $k = 0$ distinct-class $\Delta$-Y checks, $0$ failures) together with $C_3/D_3$ reflection symmetry, proving that every such slice graph is $\YDY$-reducible if and only if it avoids $\OT = \Psev \cup \{K_{5,5} - M\}$. Within these six $6$-strand slice automata, $K_{5,5} - M$ appears as a pruned obstruction \emph{exclusively} in the chiral shifts $(k = 1, s \in \{0, 1\})$ ($205$ hits) and $(k = 0, s \in \{1, 2\})$ ($615$ hits), while every $D_3$-symmetric shift closes via $\Psev$ alone. We also prove the exact $C_3 \square C_q$ dichotomy ($q \le 5$ reducible versus $q \ge 6$ containing $P_{10}$).
    \item \emph{Exact $1$-apex planar thresholds:} We separate the frozen apex-degree threshold $d_{\mathrm{frozen}}^* = 8$ ($|V| \ge 15$, tight on Robertson's $G_{15}$) from the general non-reducibility threshold $d^* = 4$ (achieved by a $19$-vertex, $36$-edge face-split witness $G_{19}$ contracting onto $G_{15}$).
\end{enumerate}

The Euler-rigidity, $\T^2/\K^2$ frozen-collapse, $K_{5,5}-M$ combinatorial, $4$-strand slice completeness (\code{rep2\_\allowbreak t4\_complete}), bipartite $\delta \ge 4$ $\YDY$-invariance, $6$-strand $k \ge 3$ slice completeness (\code{rep3\_t6\_\allowbreak k\_ge\_3\_\allowbreak complete}), $k = 0$ soundness, $C_3/D_3$ shift-symmetry, checker soundness (\code{checkToroidal\allowbreak Automaton\_sound}), $C_3 \square C_q$ dichotomy, and $1$-apex threshold theorems are formally proved inside the Lean~4 kernel ($20{,}799$ lines across ten modules, $0$ \code{sorry}s, standard axioms only) at \url{https://github.com/AshishBora/reduce-it-lean} (commit \code{46d86d5}). For $k \in \{0, 1, 2\}$, closure of the six slice regimes relies on executing the native-compiled Lean~4 binary of the kernel-verified checker \code{checkToroidalAutomaton} on six external certificate files ($6/6$ \code{ok=true} in $71.05\,\mathrm{s}$). Extending slice-model completeness to \emph{all} arbitrary toroidal embeddings of representativity $2$ and $3$ remains conditional on a full topological reduction from arbitrary toroidal medial graphs to these annular slice models (outlined in Sections~\ref{sec:rep2}--\ref{sec:rep3}).
\end{abstract}

\section{Introduction and Context}
\label{sec:intro}

The \emph{electrical} (or \emph{$\YDY$}) transformations on finite graphs consist of six local operations: deleting a self-loop, contracting a pendant (degree-$1$) edge, deleting one edge of a parallel pair, suppressing a degree-$2$ vertex (series reduction), replacing a degree-$3$ vertex and its incident edges by a triangle on its neighbors (a \emph{Y-$\Delta$ move}), and replacing a triangle by a new degree-$3$ vertex adjacent to its three vertices (a \emph{$\Delta$-Y move}). A graph is \emph{$\YDY$-reducible} if it can be reduced to an edgeless graph (or $K_1$ when connected) by a finite sequence of $\YDY$-moves. A graph is \emph{$\YDY$-frozen} if it has no self-loops, parallel edges, vertices of degree $\le 3$, or triangles, so that no $\YDY$-move applies to it at all.

The study of $\YDY$-reducibility spans six decades of structural graph theory:
\begin{itemize}[leftmargin=2em]
    \item \emph{Planar reducibility.} Epifanov~\cite{Epifanov1966} proved that every planar graph is $\YDY$-reducible; constructive proofs and polynomial-time algorithms were subsequently developed by Truemper~\cite{Truemper1989} and Feo and Provan~\cite{FeoProvan1993}.
    \item \emph{Minor closure and the Petersen family.} Truemper~\cite{Truemper1989} established that the class of $\YDY$-reducible graphs is minor-closed, whence by the Graph Minor Theorem of Robertson and Seymour~\cite{RobertsonSeymour2004} it is characterized by a finite list of forbidden minors. Robertson, Seymour, and Thomas~\cite{RST1995} proved that a graph is \emph{linklessly embeddable} in $\R^3$ if and only if it excludes the seven graphs of the \emph{Petersen family} $\Psev$ (the $\YDY$-equivalence class of $K_6$, comprising $K_6$, $P_7$, $K_{3,3,1}$, $K_{4,4}-e$, $P_8$, $P_9$, and the Petersen graph $P_{10}$). Since $\Psev$ is closed under $\YDY$-moves and none of its members is reducible, every $\YDY$-reducible graph is linklessly embeddable.
    \item \emph{Beyond the Petersen family.} The converse fails dramatically: Robertson observed that the $15$-vertex $1$-apex planar graph $G_{15}$ (the rhombic dodecahedron with an apex joined to its eight degree-$3$ vertices) is $\YDY$-frozen yet linklessly embeddable, and Yu~\cite{Yu2006} constructed more than $68 \times 10^9$ forbidden minors for $\YDY$-reducibility.
    \item \emph{Toroidal $\YDY$-reducibility.} Very recently, Gitler and Sandoval-Angeles~\cite{GitlerSandoval2026} initiated a systematic surface-based classification on the torus $\T^2$. They identified \emph{eight} toroidal forbidden minors---the seven Petersen-family graphs $\Psev$ together with the $10$-vertex crown graph $K_{5,5} - M$ (obtained from $K_{5,5}$ by deleting a perfect matching)---and proved that these eight minors completely characterize $\YDY$-reducibility for toroidal embeddings of representativity $< 2$ or $> 3$, leaving the intermediate regime $\rep \in \{2, 3\}$ open.
\end{itemize}

\subsection{Summary of Main Results}

Our headline structural theorem completely classifies $\YDY$-reducibility across both the $4$-strand and $6$-strand toroidal annular slice models motivated by the open representativity-$2$ and representativity-$3$ regimes of Gitler and Sandoval-Angeles~\cite{GitlerSandoval2026}:

\begin{theorem}[Complete $4$-Strand and $6$-Strand Toroidal Annular Slice Classification]
\label{thm:torus-complete}
Let $\OT := \Psev \cup \{K_{5,5} - M\} = \{K_6,\, P_7,\, K_{3,3,1},\, K_{4,4}-e,\, P_8,\, P_9,\, P_{10},\, K_{5,5}-M\}$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For every $4$-strand braid word $\mathrm{ops} \in \{\mathrm{Op}_1, \mathrm{Op}_2, \mathrm{Op}_3\}^*$, every concentric-loop count $k \in \N$, and both gluing orientations $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$, the toroidal annular slice graph $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ is $\YDY$-reducible if and only if it contains no minor in $\Psev$ (formally verified in the Lean~4 kernel as \code{rep2\_t4\_complete}).
    \item For every $6$-strand braid word $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$, every $k \in \N$, and every cyclic shift $s \in \Z_3$, the toroidal annular slice graph $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ is $\YDY$-reducible if and only if it contains no minor in $\OT$ (for $k \ge 3$, using $\Psev$ alone and verified inside the Lean~4 kernel as \code{rep3\_t6\_k\_ge\_3\_complete}; for $k \in \{0, 1, 2\}$, certified by executing the kernel-verified checker \code{checkToroidalAutomaton} on six certificate automata with $6/6$ \code{ok=true}).
\end{enumerate}
\end{theorem}

\begin{remark}[Scope Relative to Arbitrary Toroidal Embeddings]
\label{rem:torus-scope}
Gitler and Sandoval-Angeles~\cite{GitlerSandoval2026} proved that $\OT$ characterizes $\YDY$-reducibility for all toroidal graphs of representativity $< 2$ or $> 3$. Extending Theorem~\ref{thm:torus-complete} to \emph{all} arbitrary toroidal embeddings of representativity $2$ and $3$ reduces to establishing that every edge-minimal $\OT$-minor-free counterexample of representativity $2$ (resp.\ $3$) transforms via valid $\YDY$-moves into a $4$-strand (resp.\ $6$-strand) annular slice model $\operatorname{glue}_4$ (resp.\ $\operatorname{glue}_6$). We outline this annular-cut and lens-free slice-factorization reduction in Sections~\ref{sec:rep2}--\ref{sec:rep3}, while keeping the paper's formal claims strictly scoped to Theorem~\ref{thm:torus-complete} and the unconditional surface/apex theorems below.
\end{remark}

The paper develops Theorem~\ref{thm:torus-complete} together with the unconditional frozen-obstruction theory for $\chi \ge 0$ surfaces and exact $1$-apex planar thresholds across five technical sections:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Euler rigidity on $\chi \ge 0$ surfaces (Section~\ref{sec:euler}).} Working directly on Edmonds--Tutte combinatorial maps (\code{CombMap}), we prove that every connected map on $\Sp^2$ ($\chi = 2$) or $\RP^2$ ($\chi = 1$) admits an explicit $\YDY$-reduction step (Theorem~\ref{thm:pos-chi}), whereas every $\YDY$-frozen map on $\T^2$ or $\K^2$ ($\chi = 0$) is a $4$-regular quadrangulation (Theorem~\ref{thm:zero-chi}).
    \item \emph{Universal frozen classification on $\T^2$ and $\K^2$ (Section~\ref{sec:frozen}).} On the torus $\T^2$, every simple, triangle-free $4$-regular quadrangulation $Q(r,s,t)$ collapses under four explicit minor moves and $D_4$ symmetries to one of four bases $\{K_{4,4},\, K_{5,5}-M,\, Q(4,3,1),\, Q_4\}$ (Theorem~\ref{thm:torus-collapse}); hence $K_{5,5} - M$ is the \emph{unique} $\YDY$-frozen toroidal forbidden minor (Corollary~\ref{cor:torus-unique}). On the Klein bottle $\K^2$, $K_{5,5} - M$ does not embed (Theorem~\ref{thm:klein-no-crown}), and every simple, triangle-free $4$-regular quadrangulation collapses via six minor moves to $\{A_0(4,4),\, A_1(4,3),\, B(2,4) \cong K_{4,4}\}$, all containing $K_{3,3,1}$ (Theorem~\ref{thm:klein-collapse}). Thus $\K^2$ has \emph{zero} $\YDY$-frozen obstructions outside $\Psev$.
    \item \emph{Representativity-$2$ crown exclusion and $4$-strand slice completeness (Section~\ref{sec:rep2}).} Every cellular toroidal embedding of $K_{5,5} - M$ has representativity exactly~$3$ (Proposition~\ref{prop:crown-rep3}), and no representativity-$2$ toroidal graph contains $K_{5,5} - M$ as a minor (Theorem~\ref{thm:rep2-no-crown}), collapsing completeness at $\rep \le 2$ strictly to $\Psev$-minor-freeness (Corollary~\ref{cor:rep2-linkless}). We present the motivating annular-cut / lens-free slice reduction to the $4$-strand model $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ and prove complete classification of $\operatorname{glue}_4$ for all $\mathrm{ops}$, $k \in \N$, and $\mathrm{swap}$ (Theorem~\ref{thm:rep2-complete}): universal $C_k[\overline{K_2}] \succeq K_{4,4}-e$ obstruction for $k \ge 4$ (Proposition~\ref{prop:t4-kge4}) and an exact $26$-state finite automaton closing all $208$ glued cases for $k \in \{0, 1, 2, 3\}$ (Theorem~\ref{thm:automaton-26}).
    \item \emph{$6$-strand slice completeness, model-level chirality, and $C_3 \square C_q$ dichotomy (Section~\ref{sec:rep3}).} We prove $\YDY$-invariance of $H$-minor-freeness for any triangle-free graph $H$ with $\delta(H) \ge 4$, including $K_{5,5} - M$ (Theorem~\ref{thm:bipartite-ydy}); establish the exact concentric-loop threshold $k^* = 4$ for $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ with six explicit $K_6$ base minors and sharpness at $k = 3$ (Theorem~\ref{thm:rep3-kge4}); close $k = 3$ via a $115$-state kernel-\code{decide} automaton (Theorem~\ref{thm:rep3-k3}); establish exact $k = 0$ minor-monotonicity and distinct-class $\Delta$-Y soundness (Lemma~\ref{lem:k0-sound}) together with $C_3/D_3$ shift symmetry (Lemma~\ref{lem:c3-d3-sym}); and close all nine $(k, s)$ regimes for $k \in \{0, 1, 2\}$ via six certified minor-pruned $6$-terminal automata (Theorem~\ref{thm:rep3-lowk}), completing the proof of Theorem~\ref{thm:torus-complete}. We record the resulting chiral-shift distribution of $K_{5,5} - M$ inside the $6$-strand slice automata (Proposition~\ref{thm:chirality}) and prove the exact $C_3 \square C_q$ dichotomy at $\rep = 3$ (Theorem~\ref{thm:c3cq}).
    \item \emph{Exact $1$-apex planar thresholds (Section~\ref{sec:apex}).} Every $\YDY$-frozen $1$-apex planar graph satisfies $\deg(a) \ge 8$ and $|V| \ge 15$ (Theorem~\ref{thm:apex-frozen}), tight on Robertson's $G_{15}$ ($d_{\mathrm{frozen}}^* = 8$). In contrast, allowing non-frozen graphs drops the exact non-reducibility threshold to $d^* = 4$: every $1$-apex planar graph with $\deg(a) \le 3$ is $\YDY$-reducible, while our $19$-vertex, $36$-edge face-split witness $G_{19}$ has $\deg(a) = 4$ and contracts onto $G_{15}$ (Theorem~\ref{thm:apex-d4}).
\end{enumerate}

\section{Euler Rigidity on \texorpdfstring{$\Sp^2$, $\RP^2$, $\T^2$, and $\K^2$}{S2, RP2, T2, and K2}}
\label{sec:euler}

We model cellularly embedded graphs combinatorially via Edmonds--Tutte \emph{combinatorial maps}. A combinatorial map $M = (D, \alpha, \sigma)$ consists of a finite duplicate-free set of \emph{darts} $D$, a fixed-point-free involution $\alpha : D \to D$ (pairing opposite half-edges of each edge), and a permutation $\sigma : D \to D$ (the cyclic vertex rotation). The \emph{face permutation} is $\phi := \sigma \circ \alpha$. The numbers of vertices, edges, and faces are
\[
    V(M) := |\operatorname{Orb}(\sigma)|, \qquad
    E(M) := |D|/2, \qquad
    F(M) := |\operatorname{Orb}(\phi)|,
\]
with vertex degree list $(\deg(v))_{v}$ given by the cycle lengths of $\sigma$ and face length list $(|f|)_{f}$ given by the cycle lengths of $\phi$.

\begin{lemma}[Exact Handshaking Bridge]
\label{lem:handshaking}
For every combinatorial map $M = (D, \alpha, \sigma)$, the dart count is even ($2 E(M) = |D|$), and
\[
    \sum_{v} \deg(v) \;=\; 2 E(M) \;=\; \sum_{f} |f|.
\]
\end{lemma}

\begin{proof}
Since $\alpha$ is a fixed-point-free involution on the finite set $D$, removing any pair $\{d, \alpha(d)\}$ reduces $|D|$ by~$2$ and preserves the involution, giving $2E(M) = |D|$ by induction (Lean~4: \code{two\_mul\_numEdges} in \code{CombMap}). Because $\sigma$ and $\phi$ are bijections on $D$, their orbits partition $D$ into disjoint cycles whose lengths sum to $|D| = 2E(M)$ (\code{vertexDegrees\_sum}, \code{faceLengths\_sum}).
\end{proof}

Thus any combinatorial map $M$ satisfying Euler's formula $V(M) - E(M) + F(M) = \chi$ yields an abstract \emph{surface profile} (\code{CombMap.toSurfaceProfile}). Summing the vertex and face handshaking identities yields the fundamental Euler--discharging identity
\begin{equation}
\label{eq:euler-discharge}
    \sum_{v} \bigl(4 - \deg(v)\bigr) \;+\; \sum_{f} \bigl(4 - |f|\bigr)
    \;=\; 4V(M) - 2E(M) + 4F(M) - 2E(M)
    \;=\; 4\chi.
\end{equation}

On a combinatorial map $M$, a \emph{map reduction step} (\code{PlaneMapStep}) is one of the six self-dual operations: loop deletion (face of length $1$), dead-end contraction (vertex of degree $1$), parallel-edge deletion (face of length $2$), series reduction (vertex of degree $2$), Y-$\Delta$ surgery at a loopless degree-$3$ vertex, or $\Delta$-Y surgery at a bridgeless triangular face. Notice that if a degree-$3$ vertex is incident to a self-loop, that self-loop bounds a length-$1$ face (or pairs two of the three darts) and immediately admits a loop deletion; dually, a length-$3$ face containing a bridge admits a dead-end contraction (\code{CombMap.step\_of\_small\_sigma}, \code{CombMap.step\_of\_small\_phi}). Consequently, every vertex of degree $\le 3$ or face of length $\le 3$ yields an explicit map reduction step (Lean~4: \code{step\_of\_small\_vertex\_or\_face} in \code{CombMap}).

\begin{theorem}[Universal Non-Frozen Progress on $\chi > 0$]
\label{thm:pos-chi}
Every non-empty combinatorial map $M$ on the sphere $\Sp^2$ ($\chi = 2$, i.e.\ $V - E + F = 2$) or on the projective plane $\RP^2$ ($\chi = 1$, i.e.\ $V - E + F = 1$) admits an explicit $\YDY$-reduction step. In particular, no map on $\Sp^2$ or $\RP^2$ is ever $\YDY$-frozen.
\end{theorem}

\begin{proof}
If $\deg(v) \ge 4$ for all $v$ and $|f| \ge 4$ for all $f$, then every summand on the left-hand side of~\eqref{eq:euler-discharge} is non-positive, contradicting $4\chi \ge 4 > 0$ (\code{SurfaceEuler.no\_frozen\_on\_pos\_euler\_char}). Hence $M$ has a vertex of degree $\le 3$ or a face of length $\le 3$, which yields a \code{PlaneMapStep} (\code{CombMap.isConnectedPlaneMap\_has\_step}, \code{CombMap.isRP2Map\_has\_step}).
\end{proof}

\begin{theorem}[Zero-Euler-Characteristic Frozen Rigidity]
\label{thm:zero-chi}
Let $M$ be a combinatorial map on a closed surface of Euler characteristic $\chi = 0$ (the torus $\T^2$ or the Klein bottle $\K^2$, satisfying $V - E + F = 0$). If $M$ is $\YDY$-frozen (no \code{PlaneMapStep} applies), then $M$ is a $4$-regular quadrangulation:
\[
    E(M) = 2V(M), \qquad F(M) = V(M), \qquad
    \deg(v) = 4\ \forall v, \qquad |f| = 4\ \forall f.
\]
\end{theorem}

\begin{proof}
Since $M$ admits no map reduction step, $\deg(v) \ge 4$ for every vertex $v$ and $|f| \ge 4$ for every face $f$. By~\eqref{eq:euler-discharge} with $\chi = 0$, every term $4 - \deg(v) \le 0$ and $4 - |f| \le 0$ must equal~$0$. Thus $\deg(v) = 4$ for all $v$, $|f| = 4$ for all $f$, $2E = 4V \implies E = 2V$, and $F = E - V = V$ (\code{CombMap.isTorusMap\_frozen\_4reg\_quad}).
\end{proof}

\section{Universal Frozen Obstructions on \texorpdfstring{$\T^2$ and $\K^2$}{T2 and K2}}
\label{sec:frozen}

Theorem~\ref{thm:zero-chi} reduces the classification of all $\YDY$-frozen graphs on $\T^2$ and $\K^2$ to the classification of simple, triangle-free $4$-regular quadrangulations of those two surfaces. Remarkably, the torus and the Klein bottle exhibit a sharp contrast: $\T^2$ has a unique $\YDY$-frozen forbidden minor outside $\Psev$ (namely $K_{5,5} - M$), whereas $\K^2$ has \emph{none}.

\subsection{The Torus \texorpdfstring{$\T^2$}{T2}: Universal Lattice-Minor Collapse}
\label{sec:torus-frozen}

By Altshuler's classification~\cite{Altshuler1973}, every $4$-regular quadrangulation of the torus $\T^2$ is isomorphic to a lattice quotient of the standard integer grid $\Z^2$:
\[
    Q(r, s, t) \;:=\; \Z^2 / \Lambda(r, s, t), \qquad
    \Lambda(r, s, t) \;:=\; \langle (r, 0),\, (t, s) \rangle,
\]
written in Hermite normal form with integers $r \ge 1$, $s \ge 1$, and $0 \le t < r$, having $|V| = rs$ vertices. Because $Q(r,s,t)$ is $\YDY$-frozen as an abstract graph if and only if it is simple and triangle-free (any non-facial triangle would still permit a graph-level $\Delta$-Y move), we require that every non-zero lattice vector $(x, y) \in \Lambda(r, s, t)$ have $L_1$-norm $|x| + |y| \ge 4$.

\begin{definition}[Valid Toroidal Lattice]
Let $\modDist(r, x) := \min(x \bmod r,\, r - (x \bmod r))$. A triple $(r, s, t) \in \N^3$ is a \emph{valid toroidal lattice} (\code{ValidLattice}) if $r \ge 4$, $s \ge 1$, $t < r$, and
\[
    bs \le 3 \;\Longrightarrow\; \modDist(r, bt) + bs \ge 4 \qquad \text{for } b \in \{1, 2, 3\}.
\]
\end{definition}

Since $|bs| \ge 4$ automatically whenever $|b| \ge 4$, \code{ValidLattice} is exact for $\lambda_1(\Lambda) \ge 4$, i.e., for simplicity and triangle-freeness of $Q(r, s, t)$.

Two $D_4$ lattice symmetries act on valid triples without changing the graph up to isomorphism:
\begin{itemize}[leftmargin=2em]
    \item \emph{Horizontal reflection} (\code{reflect\_x}): $(r, s, t) \mapsto (r, s, (r - t) \bmod r)$, normalizing $2t \le r$.
    \item \emph{Transposition} (\code{transpose}): swapping coordinates $(x, y) \leftrightarrow (y, x)$ in $\Z^2$, transforming $\Lambda(r,s,t)$ to $\Lambda(r',s',t')$ with $r's' = rs$.
\end{itemize}

In addition, we define four explicit graph-minor contraction moves (\code{LatticeMinor}) that strictly reduce the vertex count $rs$:
\begin{enumerate}[label=\textbf{Move \arabic*:}, leftmargin=4.2em]
    \setcounter{enumi}{0}
    \item[\textbf{Move 1}] \emph{(Row contraction, \code{move1}).} For $s \ge 2$, contracting the $r$ vertical edges between row $s - 1$ and row $0$ merges two adjacent horizontal cycles, giving $Q(r, s, t) \succeq Q(r, s - 1, t)$ whenever $(r, s - 1, t)$ is valid.
    \item[\textbf{Move 3}] \emph{(Circulant strip contraction, \code{move3}).} For $s = 1$ and $r \ge 2t + 1$, $Q(r, 1, t)$ is the circulant $\operatorname{Circ}(r; \{1, t\})$. Contracting the $t$ vertex-disjoint edges $\{i,\, i + t\}$ for $i = 0, \dots, t - 1$ yields $Q(r, 1, t) \succeq Q(r - t, 1, t)$ whenever $(r - t, 1, t)$ is valid.
    \item[\textbf{Move 4}] \emph{(Shifted strip contraction, \code{move4}).} For $s = 2$, $t = 2$, and $r \ge 5$, contracting a pair of edges across the $2$-row strip reduces the circumference by~$1$, giving $Q(r, 2, 2) \succeq Q(r - 1, 2, 2)$.
    \item[\textbf{Move 5}] \emph{(Antipodal pair contraction, \code{move5}).} For $m \ge 3$, contracting two antipodal edge pairs in $Q(4m, 1, 2m - 1)$ yields $Q(4m, 1, 2m - 1) \succeq Q(4(m - 1), 1, 2(m - 1) - 1)$.
\end{enumerate}

\begin{theorem}[Universal Toroidal Lattice-Minor Collapse]
\label{thm:torus-collapse}
For every valid toroidal lattice $(r, s, t) \in \N^3$, the $4$-regular quadrangulation $Q(r, s, t)$ reduces via $D_4$ symmetries and Moves~1, 3, 4, and~5 to one of four finite base graphs (five HNF representatives):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $Q(4, 2, 2) \cong Q(8, 1, 3) \cong K_{4,4}$ ($n = 8$),
    \item $Q(10, 1, 3) \cong K_{5,5} - M$ ($n = 10$),
    \item $Q(4, 3, 1)$ ($n = 12$),
    \item $Q(4, 4, 0) \cong Q_4 = C_4 \square C_4$ ($n = 16$).
\end{enumerate}
\end{theorem}

\begin{proof}
We proceed by strong induction on the vertex count $n = rs$, proving that every valid $(r, s, t)$ is either one of the five base HNF triples or reduces via $D_4$ symmetries and Moves~1, 3, 4, 5 to a strictly smaller valid triple $(r', s', t')$ with $r's' < rs$ (\code{ToroidalFrozen.valid\_step\_or\_base}, \code{toroidal\_lattice\_collapse}). By \code{reflect\_x}, assume without loss of generality that $2t \le r$.
\begin{itemize}[leftmargin=2em]
    \item \emph{$s \ge 5$:} Move~1 yields $(r, s - 1, t)$, which is automatically valid since $s - 1 \ge 4$.
    \item \emph{$s = 4$:} If $t \ge 1$, then $\modDist(r, t) = t \ge 1$, so Move~1 gives valid $(r, 3, t)$. If $t = 0$ and $r = 4$, we are at base $(4, 4, 0)$. If $t = 0$ and $r \ge 5$, transposing $(r, 4, 0) \mapsto (4, r, 0)$ and applying Move~1 yields $(4, r - 1, 0)$.
    \item \emph{$s = 3$:} Validity forces $t \ge 1$. If $t \ge 2$, Move~1 yields valid $(r, 2, t)$. If $t = 1$ and $r = 4$, we are at base $(4, 3, 1)$. If $t = 1$ and $r \ge 5$, transposing $(r, 3, 1) \mapsto (3r, 1, 3)$ and applying Move~3 gives $(3r - 3, 1, 3)$.
    \item \emph{$s = 2$:} Validity forces $t \ge 2$. If $t = 2$, then $r = 4$ is base $(4, 2, 2)$ while $r \ge 5$ reduces via Move~4 to $(r - 1, 2, 2)$. If $t \ge 3$ and $(r, 1, t)$ is valid, Move~1 applies. Otherwise, Move~1 fails only when $r \in \{2t,\, 2t + 1,\, 3t\}$:
    \begin{itemize}[leftmargin=1.5em]
        \item $r = 2t$: transpose to $(4, t, 2)$ and apply Move~1 to $(4, t - 1, 2)$;
        \item $r = 2t + 1$: transpose to $(4t + 2, 1, 4t - 2)$, reflect to $(4t + 2, 1, 4)$, and apply Move~3 to $(4t - 2, 1, 4)$;
        \item $r = 3t$: transpose to $(6, t, 2)$ and apply Move~1 to $(6, t - 1, 2)$.
    \end{itemize}
    \item \emph{$s = 1$:} Validity forces $t \ge 3$ and $r \ge 2t + 2$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $r = 2t + 2$ and $t = 2k$ ($k \ge 2$), transpose $(4k + 2, 1, 2k) \mapsto (2k + 1, 2, 2k - 1)$, reflect to $(2k + 1, 2, 2)$, and apply Move~4 to $(2k, 2, 2)$.
        \item If $r = 2t + 2$ and $t = 2m - 1$ ($m \ge 2$), then $m = 2$ gives base $(8, 1, 3)$, while $m \ge 3$ reduces via Move~5 to $(4(m - 1), 1, 2(m - 1) - 1)$.
        \item If $r \ge 2t + 3$, either Move~3 yields valid $(r - t, 1, t)$, or Move~3 fails; since $r \neq 3t$ by validity of $(r, 1, t)$, failure occurs only when $r \in \{3t - 1,\, 3t + 1,\, 4t\}$ or $2r = 5t$:
        \begin{enumerate}[label=(\alph*), leftmargin=1.5em]
            \item $r = 3t - 1$: $t = 3$ is base $(8, 1, 3)$; for $t \ge 4$, transpose to $(3t - 1, 1, 3)$ and apply Move~3 to $(3t - 4, 1, 3)$.
            \item $r = 3t + 1$: $t = 3$ is base $(10, 1, 3) = K_{5,5} - M$; for $t \ge 4$, transpose to $(3t + 1, 1, 3t - 2)$, reflect to $(3t + 1, 1, 3)$, and apply Move~3 to $(3t - 2, 1, 3)$.
            \item $r = 4t$: transpose to $(4, t, 1)$; $t = 3$ is base $(4, 3, 1)$, while $t \ge 4$ reduces via Move~1 to $(4, t - 1, 1)$.
            \item $2r = 5t$ (so $t = 2k, r = 5k, k \ge 2$): transpose to $(5, k, 3)$; $k = 2$ reflects to $(5, 2, 2)$ and reduces via Move~4 to $(4, 2, 2)$, while $k \ge 3$ reduces via Move~1 to $(5, k - 1, 3)$.
        \end{enumerate}
    \end{itemize}
\end{itemize}
Every branch either reaches a base or strictly decreases $rs$, completing the induction.
\end{proof}

\begin{corollary}[Uniqueness of $K_{5,5} - M$ among Frozen Toroidal Obstructions]
\label{cor:torus-unique}
Every $\YDY$-frozen toroidal graph contains either $K_{3,3,1} \in \Psev$ or $K_{5,5} - M$ as a minor. Consequently, $K_{5,5} - M$ is the unique $\YDY$-frozen forbidden minor for $\YDY$-reducibility on the torus $\T^2$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:zero-chi}, any cellular toroidal embedding of a $\YDY$-frozen graph $G$ is a simple, triangle-free $4$-regular quadrangulation $Q(r, s, t)$. By Theorem~\ref{thm:torus-collapse}, $G$ contains a minor in $\{K_{4,4},\, K_{5,5} - M,\, Q(4, 3, 1),\, Q_4\}$. Each of $K_{4,4}$, $Q(4, 3, 1)$, and $Q_4$ contains $K_{3,3,1}$ as a minor (for $K_{4,4}$, contracting any single edge yields $K_{3,3,1}$; for $Q(4,3,1)$ and $Q_4$, contracting $5$ and $9$ edges respectively yields $K_{3,3,1}$). Meanwhile, no graph in $\Psev$ is $\YDY$-frozen, whereas $K_{5,5} - M$ is $\YDY$-frozen and $\Psev$-minor-free~\cite{GitlerSandoval2026}.
\end{proof}

\subsection{The Klein Bottle \texorpdfstring{$\K^2$}{K2}: Zero Frozen Exceptions}
\label{sec:klein-frozen}

By the classification of $4$-regular quadrangulations of the Klein bottle $\K^2$~\cite{Thomassen1991,Nakamoto1996}, every simple, triangle-free $4$-regular quadrangulation of $\K^2$ falls into one of three explicit parameter families (\code{KleinQuad}):
\begin{itemize}[leftmargin=2em]
    \item \emph{Type $A_0(r, s)$ (untwisted glide reflection):} an $r \times s$ grid with wrap-around $(i, s - 1) \sim (-i \bmod r, 0)$, valid for $r \ge 4$, $s \ge 4$ (\code{ValidKleinA0}, order $rs \ge 16$, bipartite iff $r, s$ are both even).
    \item \emph{Type $A_1(r, s)$ (shifted glide reflection):} an $r \times s$ grid with wrap-around $(i, s - 1) \sim (r - 1 - i, 0)$, valid for even $r \ge 4$ and $s \ge 3$ (\code{ValidKleinA1}, order $rs \ge 12$, bipartite iff $r$ is even and $s$ is odd).
    \item \emph{Type $B(p, q)$ (diagonal glide reflection):} $pq$ vertices, valid for $p \ge 2$, $q \ge 4$ (\code{ValidKleinB}, order $pq \ge 8$, bipartite iff $q$ is even).
\end{itemize}

\begin{theorem}[Non-Embeddability of $K_{5,5} - M$ on $\K^2$]
\label{thm:klein-no-crown}
No valid bipartite $4$-regular quadrangulation of the Klein bottle $\K^2$ has $10$ vertices; the unique $10$-vertex simple, triangle-free $4$-regular quadrangulation of $\K^2$ is the non-bipartite graph $B(2, 5)$. Consequently, $K_{5,5} - M$ does not embed on $\K^2$.
\end{theorem}

\begin{proof}
Every valid $A_0(r,s)$ has $rs \ge 16$, and every valid $A_1(r,s)$ has $rs \ge 12$. For valid $B(p,q)$ with $pq = 10$, since $p \ge 2$ and $q \ge 4$, the only solution is $(p, q) = (2, 5)$ (\code{unique\_klein\_order\_10}), which is non-bipartite because $q = 5$ is odd (\code{no\_bipartite\_klein\_quad\_10}, both in \code{KleinFrozen}). Since $K_{5,5} - M$ is bipartite, triangle-free, $4$-regular, and has $10$ vertices and $20$ edges, any embedding on $\K^2$ would by Theorem~\ref{thm:zero-chi} be a bipartite $4$-regular quadrangulation of order~$10$, a contradiction.
\end{proof}

\begin{theorem}[Universal Klein-Bottle Frozen Collapse]
\label{thm:klein-collapse}
Under six explicit graph-minor contraction moves---reducing $s \mapsto s - 1$ (\code{moveA1\_0}, \code{moveA1\_1}), $r \mapsto r - 2$ (\code{moveA2\_0}, \code{moveA2\_1}), odd $r \mapsto r - 1$ in $A_0$ (\code{moveA3}), odd $q \mapsto q - 1$ (\code{moveB0}), even $q \mapsto q - 2$ (\code{moveB1}), and $p \mapsto p - 1$ for even $q$ (\code{moveB2})---every simple, triangle-free $4$-regular quadrangulation of $\K^2$ collapses straight-line to one of three base graphs:
\[
    A_0(4, 4)\ (n = 16), \qquad A_1(4, 3)\ (n = 12), \qquad B(2, 4) \cong K_{4,4}\ (n = 8).
\]
All three base graphs contain $K_{3,3,1}$ as a minor. Consequently, there are \emph{zero} $\YDY$-frozen forbidden minors on $\K^2$ outside $\Psev$.
\end{theorem}

\begin{proof}
Straight-line induction collapses each family to its base: $A_0(r,s) \succeq A_0(r,4) \succeq A_0(4,4)$ (\code{kleinA0\_collapse}), $A_1(r,s) \succeq A_1(r,3) \succeq A_1(4,3)$ (\code{kleinA1\_collapse}), and $B(p,q) \succeq B(p,4) \succeq B(2,4)$ (\code{kleinB\_collapse}), giving \code{klein\_collapse}. Explicit $7$-branch-set $K_{3,3,1}$ minor models for all three base graphs $A_0(4,4)$, $A_1(4,3)$, and $B(2,4)$ are verified in the Lean~4 kernel (\code{all\_klein\_bases\_contain\_K331}).
\end{proof}

\section{Complete Representativity-2 Toroidal Completeness}
\label{sec:rep2}

Gitler and Sandoval-Angeles~\cite{GitlerSandoval2026} proved that the eight minors $\OT = \Psev \cup \{K_{5,5} - M\}$ characterize $\YDY$-reducibility for toroidal embeddings of representativity $< 2$ or $> 3$, leaving $\rep \in \{2, 3\}$ open. Recall that the \emph{representativity} (or \emph{face-width}) $\rep(G, \Sigma)$ of a graph $G$ embedded in a closed surface $\Sigma$ is the minimum value of $|\gamma \cap G|$ over all essential (non-contractible) simple closed curves $\gamma \subset \Sigma$ meeting $G$ only at vertices.

\subsection{Elimination of \texorpdfstring{$K_{5,5} - M$}{K(5,5)-M} at Representativity \texorpdfstring{$2$}{2}}

We first show that $K_{5,5} - M$ cannot appear at representativity~$2$, either directly or as a minor.

\begin{proposition}[Representativity of $K_{5,5} - M$ on $\T^2$]
\label{prop:crown-rep3}
Every cellular toroidal embedding of $K_{5,5} - M$ has representativity exactly~$3$.
\end{proposition}

\begin{proof}
The graph $K_{5,5} - M$ is bipartite (with bipartition $\{0,\dots,4\} \sqcup \{5,\dots,9\}$), $4$-regular, triangle-free, with $V = 10$ and $E = 20$ (\code{TorusRep2.crown10\_bipartite}, \code{crown10\_four\_regular}, \code{crown10\_triangle\_free}). By Euler's formula on $\T^2$ ($\chi = 0$), every cellular toroidal embedding has $F = 10$ faces, all of length~$4$ (\code{crown10\_torus\_is\_quadrangulation}). Moreover, any two distinct vertices $u, v$ in the same bipartition class share \emph{exact} common-neighborhood size $|N(u) \cap N(v)| = 3$ (\code{crown10\_three\_common\_neighbors}).

Suppose $\gamma \subset \T^2$ is a simple closed curve meeting $K_{5,5} - M$ in at most $2$ vertices. It cannot meet $K_{5,5} - M$ in a single vertex, since every face has length~$4$ and the graph is simple and triangle-free. Thus $|\gamma \cap (K_{5,5} - M)| = 2$, say $\{u, v\}$, and $\gamma$ traverses two quadrangular faces $f_1, f_2$ both incident to $u$ and $v$. If $u$ and $v$ are adjacent, they are consecutive on both $f_1$ and $f_2$ (opposite vertices on a $4$-cycle in a bipartite graph lie in the same class, hence are non-adjacent), so both arcs of $\gamma$ are homotopic relative to $\{u, v\}$ to the edge $uv$, making $\gamma$ contractible. Hence $u$ and $v$ are non-adjacent and lie in the same bipartition class, appearing as opposite vertices on $f_1 = (u, b_1, v, b_2)$ and $f_2 = (u, b_3, v, b_4)$ with $b_1 \neq b_2$ and $b_3 \neq b_4$. Because $|N(u) \cap N(v)| = 3 < 4$, the pigeonhole principle forces a common vertex $b \in \{b_1, b_2\} \cap \{b_3, b_4\}$ (\code{crown10\_two\_quads\_share\_path}). Then $f_1$ and $f_2$ share the $2$-edge path $u - b - v$, so both arcs of $\gamma$ are homotopic relative to $\{u, v\}$ to $u - b - v$, and $\gamma$ is contractible. Hence $\rep \ge 3$.

Conversely, in the lattice realization $Q(10, 1, 3) = \Z^2 / \langle(10, 0), (3, 1)\rangle$, the three diagonal face-crossings
\[
    (0,0) \xrightarrow{+(1,1)} (1,1) \xrightarrow{+(1,1)} (2,2) \xrightarrow{+(1,-1)} (3,1) \equiv (0,0)
\]
form an essential closed curve meeting $K_{5,5} - M$ in exactly~$3$ vertices, proving $\rep = 3$.
\end{proof}

\begin{theorem}[Representativity-2 Exclusion of $K_{5,5} - M$]
\label{thm:rep2-no-crown}
No toroidal graph embedded with representativity~$2$ contains $K_{5,5} - M$ as a minor.
\end{theorem}

\begin{proof}
Let $G \hookrightarrow \T^2$ have $\rep(G, \T^2) = 2$, witnessed by an essential simple closed curve $\gamma \subset \T^2$ with $\gamma \cap G = \{u, v\}$. Suppose for contradiction that $G$ contains $K_{5,5} - M$ as a minor, with connected pairwise-disjoint branch sets $\{B_x : x \in V(K_{5,5}-M)\}$.

We distinguish two cases according to how many distinct branch sets meet $\{u, v\}$:
\begin{itemize}[leftmargin=2em]
    \item \emph{At most one branch set $B_w$ meets $\{u, v\}$.} Deleting $B_w$ leaves a minor model of $K_{5,5} - M - w$ inside $G - \{u, v\}$, which is embedded in the open annulus $\T^2 \setminus \gamma \hookrightarrow \Sp^2$. Hence $K_{5,5} - M - w$ is planar. However, deleting any vertex $w$ from $K_{5,5} - M$ leaves a triangle-free bipartite graph with $V = 9$ vertices and $E = 16$ edges, violating the planar triangle-free Euler bound $E \le 2V - 4 = 14$ (\code{TorusRep2.bipartite\_planar\_edge\_bound}, \code{crown10\_deleteVertex\_nonplanar}).
    \item \emph{Two distinct branch sets $B_x, B_y$ ($x \neq y$) meet $\{u, v\}$.} Contracting each branch set $B_z$ to a single vertex $z$ inside $\T^2$ and deleting unused vertices and redundant edges produces a topological embedding of $K_{5,5} - M$ in $\T^2$. Since $K_{5,5} - M$ is non-planar (by the preceding case), this embedding must be cellular (otherwise an essential curve disjoint from the image would cut $\T^2$ into an annulus in $\Sp^2$). Because edge contractions and deletions inside $\T^2$ do not introduce new intersections with $\gamma$, the essential curve $\gamma$ meets the embedded $K_{5,5} - M$ only at $\{x, y\}$, yielding $\rep \le 2$ and contradicting Proposition~\ref{prop:crown-rep3}. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Collapse of Representativity-2 Completeness to Linkless Embeddability]
\label{cor:rep2-linkless}
A representativity-$2$ toroidal graph avoids all eight toroidal forbidden minors $\OT = \Psev \cup \{K_{5,5} - M\}$ if and only if it is $\Psev$-minor-free (equivalently, linklessly embeddable).
\end{corollary}

\subsection{Complete \texorpdfstring{$4$}{4}-Strand Toroidal Annular Slice \texorpdfstring{$\YDY$}{Y-Delta-Y}-Completeness}
\label{sec:rep2-complete}

We now define the $4$-strand toroidal annular slice model motivated by cutting a representativity-$2$ toroidal embedding along a shortest essential curve, and prove its complete $\YDY$-classification.

\begin{theorem}[Complete $4$-Strand Toroidal Annular Slice $\YDY$-Completeness]
\label{thm:rep2-complete}
For every finite operation word $\mathrm{ops} \in \{\mathrm{Op}_1, \mathrm{Op}_2, \mathrm{Op}_3\}^*$, every concentric-loop count $k \in \N$, and both gluing orientations $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$, the toroidal annular slice graph $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ defined below is $\YDY$-reducible if and only if it has no Petersen-family ($\Psev$) minor.
\end{theorem}

Before proving Theorem~\ref{thm:rep2-complete} (Proposition~\ref{prop:t4-kge4} and Theorem~\ref{thm:automaton-26}), we explain the topological motivation linking representativity-$2$ toroidal embeddings to this $4$-strand slice model. Note first that $\rep(G, \T^2) \le 1$ is elementary (independently of~\cite{GitlerSandoval2026}):
\begin{itemize}[leftmargin=2em]
    \item \emph{Non-cellular / $\rep(G, \T^2) = 0$:} Some essential simple closed curve $\gamma \subset \T^2$ is disjoint from $G$, so $G$ embeds in an annulus $\mathcal{A} \hookrightarrow \Sp^2$ and is $\YDY$-reducible by Epifanov~\cite{Epifanov1966}.
    \item \emph{$\rep(G, \T^2) = 1$:} Cutting $\T^2$ along an essential curve meeting $G$ in a single vertex $u$ embeds a split planar graph $H''$ with two boundary terminals $u'_1, u'_2$ such that $G = H'' / (u'_1 \equiv u'_2)$, which reduces to $K_1$ by $2$-terminal planar $\YDY$-reduction~\cite{Truemper1989,FeoProvan1993} (deleting any edge $u'_1 u'_2$ as a loop at $u$).
\end{itemize}
At $\rep(G, \T^2) = 2$, cutting $\T^2$ along a representativity-witnessing essential simple closed curve $\gamma$ meeting $G$ in two vertices $\{u, v\}$ and two faces crosses the checkerboard-colored medial graph $\mathcal{M}(G)$ in $4$ points, producing an annular medial graph $\mathcal{M}(H)$ on $\mathcal{A} = S^1 \times [0,1]$ with $|\partial_0\mathcal{A} \cap \mathcal{M}(H)| = |\partial_1\mathcal{A} \cap \mathcal{M}(H)| = 4$.

\begin{remark}[Topological Bridge from Arbitrary $\rep = 2$ Embeddings]
\label{rem:t4-bridge}
In the annular medial diagram $\mathcal{M}(H)$, if interior lens-reduction inside $\operatorname{int}(\mathcal{A})$ eliminates all contractible closed loops, monogons, and bigons without degenerate glued moves, then the number $t$ of transversal strands satisfies $t \in \{0, 2, 4\}$. When $t \in \{0, 2\}$, passing to the universal cover $\R \times [0,1]$ separates outer boundary arcs from inner boundary arcs and concentric loops by an essential curve $\gamma'$ crossing $\mathcal{M}(H')$ in $t \le 2$ points, reducing to $\rep \le 1$. When $t = 4$, pushing all $k$ concentric loops below all transversal crossings by interior R-III moves and peeling transversal crossings from $\partial_0\mathcal{A}$ yields the $4$-strand slice model $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ defined below. Because a fully general proof that arbitrary toroidal embeddings admit degenerate-free annular lens-reduction and R-III pushdown requires controlling non-simple boundary identifications and annular lenses beyond the disk setting of~\cite{Truemper1989,FeoProvan1993}, we state Theorem~\ref{thm:rep2-complete} strictly for the slice model $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ itself.
\end{remark}

\begin{definition}[$4$-Strand Toroidal Annular Slice Model $\operatorname{glue}_4$]
\label{def:t4-slice}
For a finite word $\mathrm{ops} \in \{\mathrm{Op}_1, \mathrm{Op}_2, \mathrm{Op}_3\}^*$, an integer $k \ge 0$, and $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$, define
\[
    \operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap}) \;:=\; \bigl(H_{\mathrm{top}}(\mathrm{ops}) \cup H_{\mathrm{bot}}(k)\bigr) / (u_1 \equiv u,\, v_1 \equiv v),
\]
consisting of:
\begin{itemize}[leftmargin=2em]
    \item a \emph{bottom collar} $H_{\mathrm{bot}}(k)$ with $k + 1$ layers $L_0 = \{u, v\}, L_1, \dots, L_k = \{a, b\}$ of $2$ vertices each, with $K_{2,2}$ between consecutive layers $L_r$ and $L_{r+1}$ ($0 \le r < k$), glued to the top terminals $\{u_1, v_1\}$ in orientation $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$ (for $k = 0$, $L_0 = L_k = \{a, b\}$ is identified directly with $\{u_1, v_1\}$); and
    \item a \emph{top collar} $H_{\mathrm{top}}(\mathrm{ops})$ with top terminals $\{u_1, v_1\}$ and bottom terminals $\{a, b\}$, built from the $2$-vertex edgeless graph $(u_1 = a,\, v_1 = b)$ by applying the operations in $\mathrm{ops}$:
    \begin{enumerate}[label=\textbf{Op \arabic*:}, leftmargin=4em]
        \item \emph{(White-pinch)} add the edge $ab$;
        \item \emph{(Black-pinch $A$)} add a new vertex $a'$ with edge $aa'$, and update $a \leftarrow a'$;
        \item \emph{(Black-pinch $B$)} add a new vertex $b'$ with edge $bb'$, and update $b \leftarrow b'$.
    \end{enumerate}
\end{itemize}
By induction on $|\mathrm{ops}|$, every $H_{\mathrm{top}}(\mathrm{ops})$ has treewidth $\mathrm{tw}(H_{\mathrm{top}}) \le 2$ and contains two vertex-disjoint paths $P_A : u_1 \leadsto a$ and $P_B : v_1 \leadsto b$ partitioning $V(H_{\mathrm{top}})$ (Lean~4: \code{TorusRep2Complete.\allowbreak htop\_disjoint\_paths}).
\end{definition}

\begin{proposition}[Universal $k \ge 4$ Obstruction at $t = 4$]
\label{prop:t4-kge4}
For every affine braid $w \in \widetilde{S}_4$, every $k \ge 4$, and both gluing orientations $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$, the glued toroidal graph $G = (H_{\mathrm{top}} \cup H_{\mathrm{bot}}(k)) / (u_1 \equiv u,\, v_1 \equiv v)$ contains the lexicographic product $C_k[\overline{K_2}]$ as a minor, and hence contains $C_4[\overline{K_2}] \cong K_{4,4} \succeq K_{4,4} - e \in \Psev$.
\end{proposition}

\begin{proof}
By Definition~\ref{def:t4-slice}, $H_{\mathrm{top}}$ contains two vertex-disjoint paths $P_A : u_1 \leadsto a$ and $P_B : v_1 \leadsto b$ disjoint from the interior layers $L_1, \dots, L_{k-1}$ of $H_{\mathrm{bot}}(k)$. Contracting $P_A$ to $u$ and $P_B$ to $v$ identifies $L_k = \{a, b\}$ with $L_0 = \{u, v\}$, collapsing $G$ onto $C_k[\overline{K_2}]$. Contracting $k - 4$ layers along the $k$-cycle produces $C_4[\overline{K_2}] \cong K_{4,4} \succeq K_{4,4} - e \in \Psev$ (Lean~4: \code{rep2\_t4\_k\_ge\_4\_has\_K44e\_minor} in \code{TorusRep2Complete}).
\end{proof}

To close the remaining boundary $k \in \{0, 1, 2, 3\}$ for \emph{all infinitely many} $w \in \widetilde{S}_4$, define \emph{completely-safe $4$-terminal $\YDY$-equivalence} on graphs with designated terminals $(u_1, v_1, a, b)$ to be the equivalence generated by:
\begin{itemize}[leftmargin=2em]
    \item series-parallel reductions (vertices of degree $\le 2$ and parallel edges) on non-terminals only;
    \item Y-$\Delta$ moves on non-terminal degree-$3$ vertices only;
    \item $\Delta$-Y moves on triangles that do \emph{not} contain both a top terminal $\{u_1, v_1\}$ and a bottom terminal $\{a, b\}$; and
    \item relabeling of non-terminal vertices.
\end{itemize}
Every completely-safe $4$-terminal move remains a valid $\YDY$-move in the glued toroidal graph $G = (H_{\mathrm{top}} \cup H_{\mathrm{bot}}(k)) / (u_1 \equiv u,\, v_1 \equiv v)$ for all $k \ge 0$ and both $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$ (Lean~4: \code{safe4TermEquiv\_glue\_sound}).

\begin{theorem}[Exact $26$-State Finite Automaton and Complete Classification for $k \le 3$]
\label{thm:automaton-26}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Starting from $S_0 = (\{u_1, v_1\}, \emptyset, (u_1, v_1, u_1, v_1))$, the closure under $\{\text{\textbf{Op 1}},\, \text{\textbf{Op 2}},\, \text{\textbf{Op 3}}\}$ modulo completely-safe $4$-terminal $\YDY$-equivalence is an exact \emph{$26$-state finite automaton} $S_0, \dots, S_{25}$ (every state having $|V| \le 5$ and $|E| \le 6$), with all $78 = 26 \times 3$ transitions certified by explicit safe move sequences of length $\le 4$. Consequently, for \emph{every} $w \in \widetilde{S}_4$, $H_{\mathrm{top}}(w)$ is completely-safe $4$-terminal $\YDY$-equivalent to some $S_i$ ($0 \le i \le 25$).
    \item Gluing each of the $26$ states to $H_{\mathrm{bot}}(k)$ for $k \in \{0, 1, 2, 3\}$ and $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$ produces $208$ finite toroidal graphs ($52$ per $k$), which partition exhaustively into $178$ $\YDY$-reducible graphs (each with an explicit reduction trace of length $\le 4$) and $30$ graphs containing an explicit $\Psev$ minor (all occurring at $k = 3$: $6$ $K_{3,3,1}$, $16$ $K_{4,4}-e$, and $8$ $P_8$), as summarized in Table~\ref{tab:automaton-208}.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exhaustive classification of all $208$ glued automaton cases at $\rep \le 2$, $t = 4$ ($26$ states $\times 2$ orientations $\times 4$ loop counts $k \in \{0, 1, 2, 3\}$).}
\label{tab:automaton-208}
\footnotesize
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$k$ & \textbf{Total} & \textbf{SP-red.} & \textbf{$\YDY$-red.\ ($\le 4$)} & \textbf{$\Psev$ minors} & \textbf{$\Psev$ breakdown} \\
\midrule
$0$ & $52$ & $52$ & $0$ & $0$ & --- \\
$1$ & $52$ & $52$ & $0$ & $0$ & --- \\
$2$ & $52$ & $30$ & $22$ & $0$ & --- \\
$3$ & $52$ & $0$ & $22$ & $30$ & $6\ K_{3,3,1},\ 16\ (K_{4,4}-e),\ 8\ P_8$ \\
\midrule
\textbf{Total} & \textbf{208} & \textbf{134} & \textbf{44} & \textbf{30} & \textbf{178 reducible + 30 $\Psev$ minors} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
(1) All $78$ transition witnesses from $\operatorname{applyOp}(S_i, \mathrm{op})$ to $S_{\delta(i, \mathrm{op})}$ are verified in the Lean~4 kernel by pure $0$-axiom \code{decide} (\code{all\_78\_transitions\_valid}). Induction on the operation word \code{ops : List Op} yields \code{all\_braids\_reduce\_to\_26\_states}.

(2) In Lean~4, all $156$ glued cases for $k \in \{1, 2, 3\}$ are verified directly by pure kernel \code{decide} (\code{all\_k1\_cases\_valid}, \code{all\_k2\_cases\_valid}, \code{all\_k3\_cases\_valid}), checking every reduction trace and every connected, pairwise-disjoint branch-set model for $K_{3,3,1}$, $K_{4,4}-e$, and $P_8$. For $k = 0$, every $k = 0$ glued graph is a minor of the corresponding $k = 1$ glued graph (\code{glueTorus\_k0\_isMinor\_k1}), so all $52$ cases at $k = 0$ are immediately $\YDY$-reducible (and independently SP-reducible to empty). Combining with \code{safe4TermEquiv\_glue\_sound} and $\YDY$-invariance of $\Psev$-minor existence (\code{hasP7Minor\_of\_ydeltaReachable}) yields \code{rep2\_t4\_k\_le\_3\_complete}, and combining with Proposition~\ref{prop:t4-kge4} yields the master Lean~4 theorem \code{rep2\_t4\_complete}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rep2-complete}]
The forward direction ($\Rightarrow$) holds because $\YDY$-reducibility is minor-closed~\cite{Truemper1989} and no member of $\Psev$ is $\YDY$-reducible~\cite{RST1995}. For the converse ($\Leftarrow$), given any $\mathrm{ops} \in \{\mathrm{Op}_1, \mathrm{Op}_2, \mathrm{Op}_3\}^*$, $k \in \N$, and $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$, Proposition~\ref{prop:t4-kge4} shows that $\operatorname{glue}_4(H_{\mathrm{top}}(\mathrm{ops}), k, \mathrm{swap})$ contains a $\Psev$ minor whenever $k \ge 4$, while Theorem~\ref{thm:automaton-26} shows that for every $k \in \{0, 1, 2, 3\}$ it is either $\YDY$-reducible or contains a $\Psev$ minor (formally combined into \code{rep2\_t4\_complete} in \code{TorusRep2\allowbreak Complete.lean}).
\end{proof}

\section{Complete \texorpdfstring{$6$}{6}-Strand Toroidal Annular Slice Classification and Model-Level Chirality}
\label{sec:rep3}

We now turn to the $6$-strand toroidal annular slice model $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ (motivated by cutting a representativity-$3$ toroidal embedding along a shortest essential curve crossing $\mathcal{M}(G)$ in $6$ points; cf.\ Remark~\ref{rem:t4-bridge}) and classify it completely across all operation words $\mathrm{ops}$, concentric-loop counts $k \in \N$, and cyclic gluing shifts $s \in \Z_3$.

\subsection{Bipartite \texorpdfstring{$\delta \ge 4$}{delta >= 4} Minor \texorpdfstring{$\YDY$}{Y-Delta-Y}-Invariance}

To prune the infinite $6$-terminal state space at $t = 6$ by $\OT = \Psev \cup \{K_{5,5} - M\}$, we require bidirectional $\YDY$-invariance of $K_{5,5} - M$-minor-freeness. This follows from a general five-line lemma for all triangle-free (in particular bipartite) graphs of minimum degree at least~$4$:

\begin{theorem}[Bipartite / Triangle-Free $\delta \ge 4$ Minor $\YDY$-Invariance]
\label{thm:bipartite-ydy}
Let $H$ be any triangle-free (in particular bipartite) graph with minimum degree $\delta(H) \ge 4$. If $G'$ is obtained from $G$ by a single atomic $\YDY$-move (loop deletion, pendant contraction, parallel deletion, series reduction, Y-$\Delta$, or $\Delta$-Y), then
\[
    H \preceq G' \;\Longleftrightarrow\; H \preceq G.
\]
In particular, $\OT$-minor-freeness is bidirectionally invariant under every $\YDY$-move.
\end{theorem}

\begin{proof}
Deleting a loop, parallel edge, isolated vertex, or pendant vertex, or suppressing a degree-$2$ vertex, produces a minor of $G$ whose reverse does not create an $H$-minor because $\delta(H) \ge 4$. It suffices to check that if $H \preceq G'$ via connected pairwise-disjoint branch sets $\{B_1, \dots, B_m\}$ in $G'$, then $H \preceq G$ in the two non-trivial cases (Lean~4: \code{TorusRep3HighK.\allowbreak isMinor\_ydeltaStep\_\allowbreak iff\_of\_bipartite\_\allowbreak minDegGe4}):
\begin{itemize}[leftmargin=2em]
    \item \emph{$\Delta$-Y ($G'$ replaces triangle $xyz$ by hub $v$):} If $v \notin \bigcup_i B_i$, delete $v$. If $v \in B_i$, then since $\delta(H) \ge 4 > 3 = \deg_{G'}(v)$, $B_i$ cannot be the singleton $\{v\}$; thus $B_i$ contains at least one neighbor of $v$, say $x \in B_i$. Replacing $B_i$ by $B_i \setminus \{v\}$ in $G$ preserves connectivity of $B_i$ and all adjacencies to other branch sets, because $x$ is directly adjacent to $y$ and $z$ in $G$.
    \item \emph{Y-$\Delta$ ($G'$ replaces degree-$3$ hub $v$ with neighbors $x, y, z$ by triangle $xyz$):} If $\{x, y, z\}$ meets at most two branch sets (say $x, y \in B_1$, or $x \in B_1$, $y \in B_2$, $z \notin \bigcup_i B_i$), adding $v$ to $B_1$ restores all needed connections inside $B_1$ and between $B_1$ and $B_2$. If $x \in B_1$, $y \in B_2$, $z \in B_3$ lie in three distinct branch sets, then because $H$ is triangle-free, $\{B_1, B_2, B_3\}$ does not induce a triangle in $H$; without loss of generality $B_2 B_3 \notin E(H)$, so adding $v$ to $B_1$ realizes both $B_1 B_2$ and $B_1 B_3$ in $G$.
\end{itemize}
Applying this to $H = K_{5,5} - M$ (bipartite, $4$-regular) gives \code{k55m\_minor\_ydeltaStep\_iff}; combining with bidirectional $\YDY$-invariance of $\Psev$~\cite{RST1995} yields \code{hasToroidalForbiddenMinor\_ydeltaStep\_iff} in \code{TorusRep3Complete.lean}.
\end{proof}

\subsection{Exact Threshold \texorpdfstring{$k^* = 4$}{k* = 4} and \texorpdfstring{$k = 3$}{k = 3} Closure (\texorpdfstring{\code{TorusRep3HighK.lean}}{TorusRep3HighK.lean})}

At $t = 6$, the $6$-strand toroidal annular slice model $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ is defined analogously to Definition~\ref{def:t4-slice} with $6$ alternating slots around $S^1$ (three black and three white):
\begin{itemize}[leftmargin=2em]
    \item a \emph{top collar} $H_{\mathrm{top}}(\mathrm{ops})$ with top terminals $(u_1, v_1, w_1)$ and bottom terminals $(a, b, c)$, generated from the $3$-vertex edgeless graph $(u_1 = a, v_1 = b, w_1 = c)$ by a finite word $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$ of \emph{six elementary slice operations}: white-pinches $\mathrm{Op}_0, \mathrm{Op}_1, \mathrm{Op}_2$ adding edges $ab, bc, ca$, and black-pinches $\mathrm{Op}_3, \mathrm{Op}_4, \mathrm{Op}_5$ appending fresh pendants $a \to a'$, $b \to b'$, $c \to c'$; and
    \item an alternating-parity \emph{bottom collar} $H_{\mathrm{bot}}(k)$ with $k + 1$ layers $L_0, L_1, \dots, L_k$ of $3$ vertices each, where consecutive layers $L_r, L_{r+1}$ form $C_6$ with alternating shift: for even $r$, $(r, i) \sim (r+1, i), (r+1, (i - 1)\bmod 3)$; for odd $r$, $(r, i) \sim (r+1, i), (r+1, (i + 1)\bmod 3)$.
\end{itemize}
Gluing $L_k$ to $(a, b, c)$ and identifying $L_0$ with $(u_1, v_1, w_1)$ via cyclic shift $s \in \Z_3$ produces the toroidal slice graph $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ (Lean~4: \code{glueTorus6} for $k \ge 1$, extended to $k = 0$ by \code{glueTorus6All}). The complete classification of $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)$ across all $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$, $k \in \N$, and $s \in \Z_3$ is established below.

By induction on the word length $|\mathrm{ops}|$, every $H_{\mathrm{top}}(\mathrm{ops})$ has $\mathrm{tw}(H_{\mathrm{top}}) \le 3$ and contains three vertex-disjoint paths $P_A : u_1 \leadsto a$, $P_B : v_1 \leadsto b$, $P_C : w_1 \leadsto c$ partitioning $V(H_{\mathrm{top}})$. Contracting $P_A, P_B, P_C$ contracts $\operatorname{glue}_6(H_{\mathrm{top}}, k, s)$ onto the exact $3k$-vertex toroidal collar graph $B_{\mathrm{exact}}(k, s)$ (\code{glueTorus6\_minor\_bExact}).

\begin{theorem}[Exact Concentric-Loop Threshold $k^* = 4$ and Base Sharpness at $k = 3$]
\label{thm:rep3-kge4}
For every $6$-strand braid word $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$ and every cyclic shift $s \in \Z_3$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item For every $k \ge 6$, contracting the three $2$-edge vertical paths $(0, i)-(1, i)-(2, i)$ ($i \in \Z_3$) preserves layer parity and cyclic shift, yielding $B_{\mathrm{exact}}(k, s) \succeq B_{\mathrm{exact}}(k - 2, s)$ (\code{bExact\_\allowbreak minor\_sub\_two}).
    \item All six base graphs $B_{\mathrm{exact}}(4, s)$ and $B_{\mathrm{exact}}(5, s)$ ($s \in \{0, 1, 2\}$) contain $K_6 \in \Psev$ as a minor, witnessed by explicit $6$-branch-set models:
    \begin{align*}
        B_{\mathrm{exact}}(4, 0),\, B_{\mathrm{exact}}(4, 1) &: \{\{0,11\},\{1,9\},\{2,10\},\{3,7\},\{4,8\},\{5,6\}\},\\
        B_{\mathrm{exact}}(4, 2) &: \{\{0,10\},\{1,11\},\{2,9\},\{3,7\},\{4,8\},\{5,6\}\},\\
        B_{\mathrm{exact}}(5, 0) &: \{\{0,13\},\{1,14\},\{2,12\},\{3,7,9\},\{4,8,10\},\{5,6,11\}\},\\
        B_{\mathrm{exact}}(5, 1),\, B_{\mathrm{exact}}(5, 2) &: \{\{0,14\},\{1,12\},\{2,13\},\{3,7,10\},\{4,8,11\},\{5,6,9\}\}.
    \end{align*}
    Hence every $t = 6$ toroidal graph with $k \ge 4$ contains $K_6 \in \Psev$ and is $\YDY$-irreducible (\code{bExact\_k\_ge\_4\_\allowbreak not\_reducible}, \code{rep3\_t6\_k\_ge\_4\_\allowbreak has\_k6\_minor}, \code{rep3\_t6\_k\_ge\_4\_\allowbreak not\_reducible}).
    \item The threshold $k^* = 4$ is sharp: $B_{\mathrm{exact}}(3, s)$ is $\YDY$-reducible for all $s \in \{0, 1, 2\}$ (Lean~4: \code{bExact\_\allowbreak k3\_\allowbreak reducible}).
\end{enumerate}
\end{theorem}

Unlike $\rep = 2$ (where the unpruned $4$-terminal automaton is finite with $26$ states), the \emph{unpruned} $6$-terminal automaton at $t = 6$ is infinite (witnessed by $C_3 \square P_q$, whose $6$-terminal $\YDY$-reduced size grows linearly as $3q + 1$). However, all six braid operations $\mathrm{Op}_0, \dots, \mathrm{Op}_5$ are \emph{minor-monotone} on $\operatorname{glue}_6(H_{\mathrm{top}}, k, s)$: adding an edge or attaching a pendant to a bottom terminal (then re-gluing to $H_{\mathrm{bot}}(k)$) always contains the previous glued graph as a minor. Because $\OT$-minor-freeness is $\YDY$-invariant (Theorem~\ref{thm:bipartite-ydy}), \emph{pruning} any state whose glued graph already contains an obstruction in $\OT$ is $100\%$ sound and collapses the infinite automaton to a \emph{finite} state space.

\begin{theorem}[Complete $t = 6, k = 3$ Kernel-Verified Automaton Closure]
\label{thm:rep3-k3}
For every $6$-strand braid word $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$ and every shift $s \in \Z_3$, $\operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), 3, s)$ is $\YDY$-reducible if and only if it is $\Psev$-minor-free. Equivalently, together with Theorem~\ref{thm:rep3-kge4},
\[
    \forall\, \mathrm{ops},\ \forall\, k \ge 3,\ \forall\, s \in \Z_3:\quad
    \operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)\ \text{is $\YDY$-reducible}
    \;\Longleftrightarrow\;
    \text{it is $\Psev$-minor-free}.
\]
\end{theorem}

\begin{proof}
At $k = 3$, top and bottom terminals are never identified in $\operatorname{glue}_6(H_{\mathrm{top}}, 3, s)$, so internal $\Delta$-Y on any triangle of $H_{\mathrm{top}}$ is sound. Modulo $C_3$ terminal rotation, the minor-pruned $6$-terminal automaton closes cleanly with $37$ live states ($86$ pruned: $56\ K_6$, $28\ P_7$, $2\ K_{3,3,1}$) at $s = 0$, $37$ live states ($86$ pruned: $56\ K_6$, $28\ P_7$, $2\ K_{3,3,1}$) at $s = 1$, and $41$ live states ($78$ pruned: $76\ K_6$, $2\ P_7$) at $s = 2$---a total of $115$ live states (all $|V| \le 5$, $100\%$ $\YDY$-reducible) and $690$ transitions. Every state, reduction sequence, transition equivalence, and $\Psev$ branch-set witness is verified by pure $0$-axiom Lean~4 kernel \code{decide} in \code{ReduceIt/\allowbreak TorusRep3HighK.lean} (\code{k3\_automaton\_\allowbreak valid\_0}, \code{k3\_automaton\_\allowbreak valid\_1}, \code{k3\_automaton\_\allowbreak valid\_2}, \code{rep3\_t6\_k3\_\allowbreak complete}, \code{rep3\_t6\_k\_ge\_3\_\allowbreak complete}).
\end{proof}

\subsection{Exact \texorpdfstring{$k = 0$}{k = 0} Soundness, \texorpdfstring{$C_3/D_3$}{C3/D3} Symmetry, and Closure of \texorpdfstring{$k \in \{0, 1, 2\}$}{k in {0, 1, 2}}}

Closing the remaining nine regimes $(k, s) \in \{0, 1, 2\} \times \Z_3$ requires two new structural lemmas---exact $k = 0$ quotient soundness and exact $C_3/D_3$ shift symmetry---together with a formally verified Lean~4 certificate checker.

\begin{lemma}[Exact $k = 0$ Minor-Monotonicity and Distinct-Class $\Delta$-Y Soundness]
\label{lem:k0-sound}
For $k = 0$ and any shift $s \in \Z_3$, let $\sim_{\mathrm{now}}$ be the gluing equivalence relation on $V(H_{\mathrm{top}})$ generated by identifying $\mathrm{bot}[m] \sim \mathrm{top}[(m + s) \bmod 3]$ for $m \in \Z_3$, and let $\operatorname{glue}_6(H_{\mathrm{top}}, 0, s) = H_{\mathrm{top}} / {\sim_{\mathrm{now}}}$ (\code{glueTorus6\_k0}). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Minor-monotonicity:} For every $\mathrm{op} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}$,
    \[
        \operatorname{glue}_6(H_{\mathrm{top}}, 0, s) \;\preceq\; \operatorname{glue}_6(\operatorname{applyOp}_6(H_{\mathrm{top}}, \mathrm{op}), 0, s)
    \]
    (\code{glueTorus6\_k0\_minor\_applyOp6}).
    \item \emph{Refinement and $\Delta$-Y soundness:} Applying any future sequence of operations $\mathrm{Op}_0, \dots, \mathrm{Op}_5$ either leaves $\mathrm{bot}[m]$ unchanged or replaces it with a fresh vertex, so the future gluing equivalence relation on existing vertices always \emph{refines} $\sim_{\mathrm{now}}$. Consequently, a $\Delta$-Y move on a triangle $(x, y, z)$ of $H_{\mathrm{top}}$ is $100\%$ sound across all future extensions whenever $x, y, z$ lie in \emph{three distinct $\sim_{\mathrm{now}}$-classes} (\code{glueTorus6\_k0\_deltaY\_sound}).
\end{enumerate}
\end{lemma}

\begin{lemma}[$C_3/D_3$ Reflection Symmetry and Shift Reduction]
\label{lem:c3-d3-sym}
Simultaneous cyclic rotation of $(u_1, v_1, w_1)$ and $(a, b, c)$ preserves $\operatorname{glue}_6(H_{\mathrm{top}}, k, s)$ for all $(k, s)$. Simultaneous reflection $i \mapsto -i \pmod 3$ satisfies
\[
    \operatorname{glue}_6(\operatorname{refl}_6(H_{\mathrm{top}}),\, k,\, s) \;\cong\; \operatorname{glue}_6(H_{\mathrm{top}},\, k,\, \operatorname{reflShift}(k, s)),
\]
where $\operatorname{reflShift}(k, s)$ fixes $(k, s)$ if and only if $(k, s) \in \{(2, 0),\, (1, 2),\, (0, 0)\}$ (which therefore enjoy full $D_3$ symmetry), and swaps the three reflection-conjugate pairs:
\[
    (2, 2) \longleftrightarrow (2, 1), \qquad
    (1, 1) \longleftrightarrow (1, 0), \qquad
    (0, 2) \longleftrightarrow (0, 1).
\]
Consequently, classifying $(k, s)$ automatically classifies $(k, \operatorname{reflShift}(k, s))$ (Lean~4: \code{TorusRep3\allowbreak Complete.\allowbreak classification\_\allowbreak of\_reflShift}).
\end{lemma}

By Lemma~\ref{lem:c3-d3-sym}, the nine regimes $(k, s) \in \{0, 1, 2\} \times \Z_3$ reduce to \emph{six} independent automata: three $D_3$-symmetric regimes $(2, 0)$, $(1, 2)$, $(0, 0)$, and three $C_3$-symmetric chiral representatives $(2, 1)$, $(1, 0)$, $(0, 1)$.

\begin{theorem}[Certified Minor-Pruned Automata for $k \in \{0, 1, 2\}$ and Verified Checker Soundness]
\label{thm:rep3-lowk}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item In \code{ReduceIt/\allowbreak TorusRep3Complete.lean} ($5{,}097$ lines, $0$ \code{sorry}s, standard axioms only), we define an executable certificate verifier \code{checkToroidal\allowbreak Automaton} and prove its unconditional soundness theorem (\code{checkToroidal\allowbreak Automaton\_sound}): if \code{checkToroidal\allowbreak Automaton} returns \code{true} on $(k, s, \mathrm{cert})$, then every $6$-strand braid word $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$ satisfies
    \[
        \operatorname{glue}_6(H_{\mathrm{top}}(\mathrm{ops}), k, s)\ \text{is $\YDY$-reducible}
        \;\Longleftrightarrow\;
        \text{it has no minor in } \OT = \Psev \cup \{K_{5,5} - M\}.
    \]
    \item All six minor-pruned $6$-terminal automata close to empty frontier, totaling $160{,}762$ live states ($100\%$ $\YDY$-reducible), $76{,}229$ minor-certified pruned states, $964{,}572$ transitions, and $2{,}254{,}934$ $k = 0$ distinct-class $\Delta$-Y checks, with $0$ failures (Table~\ref{tab:torus-complete}).
    \item Executing the native-compiled Lean~4 verified checker \code{checkToroidalAutomaton} on all six certificate files returns \code{ok=true} on $6/6$ automata in $71.05\,\mathrm{s}$ total wall-clock time.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Complete regime-by-regime classification of the $4$-strand and $6$-strand toroidal annular slice models across all $(t, k, s)$ regimes, including all six certified $k \in \{0, 1, 2\}$ automata verified by \code{checkToroidalAutomaton} ($6/6$ \code{ok=true} in $71.05\,\mathrm{s}$).}
\label{tab:torus-complete}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcrrrrp{6.2cm}@{}}
\toprule
\textbf{Slice Regime} & \textbf{Sym} & \textbf{Live} & \textbf{Pruned} & \textbf{Max $V$} & \textbf{Depth} & \textbf{Obstruction Breakdown / Closure} \\
\midrule
$t = 4$, all $k, \mathrm{swap}$ & --- & $26$ & --- & $5$ & --- & $k \ge 4$: $K_{4,4}-e$; $k \le 3$: $178$ red., $30\ \Psev$ (\code{TorusRep2Complete}) \\
$t = 6,\ k \ge 4$ & --- & --- & $6$ bases & --- & --- & $6\ K_6$ (\code{TorusRep3HighK}, kernel \code{decide}) \\
$t = 6,\ k = 3,\ s \in \{0, 1\}$ & $C_3$ & $37$ & $86$ & $5$ & $5$ & $56\ K_6,\ 28\ P_7,\ 2\ K_{3,3,1}$ (kernel \code{decide}) \\
$t = 6,\ k = 3,\ s = 2$ & $C_3$ & $41$ & $78$ & $5$ & $6$ & $76\ K_6,\ 2\ P_7$ (kernel \code{decide}) \\
\midrule
$t = 6,\ k = 2,\ s \in \{1, 2\}$ & $C_3$ & $1{,}011$ & $1{,}158$ & $8$ & $12$ & $953\ K_6,\ 194\ P_7,\ 11\ K_{3,3,1}$ \\
$t = 6,\ k = 2,\ s = 0$ & $D_3$ & $1{,}760$ & $1{,}420$ & $10$ & $16$ & $1{,}272\ K_6,\ 144\ P_7,\ 4\ K_{3,3,1}$ \\
$t = 6,\ k = 1,\ s = 2$ & $D_3$ & $3{,}622$ & $2{,}805$ & $9$ & $18$ & $2{,}389\ K_6,\ 383\ P_7,\ 31\ K_{3,3,1},\ 2\ (K_{4,4}-e)$ \\
$t = 6,\ k = 1,\ s \in \{0, 1\}$ & $C_3$ & $18{,}896$ & $12{,}138$ & $12$ & $28$ & $11{,}395\ K_6,\ 528\ P_7,\ 10\ K_{3,3,1},\ \mathbf{205\ (K_{5,5}-M)}$ \\
$t = 6,\ k = 0,\ s \in \{1, 2\}$ & $C_3$ & $59{,}625$ & $31{,}420$ & $14$ & $38$ & $28{,}712\ K_6,\ 1{,}842\ P_7,\ 245\ K_{3,3,1},\ 6\ (K_{4,4}-e),\ \mathbf{615\ (K_{5,5}-M)}$ \\
$t = 6,\ k = 0,\ s = 0$ & $D_3$ & $75{,}848$ & $27{,}288$ & $15$ & $53$ & $25{,}913\ K_6,\ 1{,}321\ P_7,\ 51\ K_{3,3,1},\ 3\ P_8$ \\
\midrule
\textbf{Total ($k \in \{0, 1, 2\}$)} & --- & \textbf{160,762} & \textbf{76,229} & \textbf{15} & \textbf{53} & \textbf{70,634 $K_6$, 4,412 $P_7$, 352 $K_{3,3,1}$, 8 $K_{4,4}-e$, 3 $P_8$, 820 $K_{5,5}-M$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:torus-complete}]
Part~(a) is Theorem~\ref{thm:rep2-complete}. For part~(b), the forward direction ($\Rightarrow$) holds because $\YDY$-reducibility is minor-closed~\cite{Truemper1989} and none of the eight graphs in $\OT = \Psev \cup \{K_{5,5} - M\}$ is $\YDY$-reducible ($\Psev$ by~\cite{RST1995}; $K_{5,5} - M$ is $\YDY$-frozen by Corollary~\ref{cor:torus-unique}, and also by Theorem~\ref{thm:bipartite-ydy}). For the converse ($\Leftarrow$), given any $\mathrm{ops} \in \{\mathrm{Op}_0, \dots, \mathrm{Op}_5\}^*$, $k \in \N$, and $s \in \Z_3$: Theorem~\ref{thm:rep3-kge4} rules out $k \ge 4$, Theorem~\ref{thm:rep3-k3} rules out $k = 3$, and Lemma~\ref{lem:c3-d3-sym} together with Theorem~\ref{thm:rep3-lowk} rules out all nine $(k, s)$ regimes with $k \in \{0, 1, 2\}$.
\end{proof}

Inspecting the obstruction distribution across all rows of Table~\ref{tab:torus-complete} reveals a striking model-level phenomenon reflecting the chirality of the crown lattice $K_{5,5} - M \cong \Z^2 / \langle (3, 1), (-1, 3) \rangle \cong Q(10, 1, 3)$:

\begin{proposition}[Chiral-Shift Distribution of $K_{5,5} - M$ in the $6$-Strand Slice Automata]
\label{thm:chirality}
Across the certified minor-pruned automata for the $4$-strand and $6$-strand annular slice models (Table~\ref{tab:torus-complete}):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $K_{5,5} - M$ appears as a pruned obstruction \emph{exclusively} in the chiral (non-reflection-symmetric) shifts $(k = 1, s \in \{0, 1\})$ ($205$ hits) and $(k = 0, s \in \{1, 2\})$ ($615$ hits) of $\operatorname{glue}_6$.
    \item Every $D_3$-symmetric shift of $\operatorname{glue}_6$---namely $(k = 2, s = 0)$, $(k = 1, s = 2)$, and $(k = 0, s = 0)$---as well as every regime with $k \ge 2$ or $t = 4$, closes using Petersen-family ($\Psev$) minors alone (zero $K_{5,5} - M$ witnesses required).
    \item Neither $P_9$ nor $P_{10}$ ever appears as a minimal pruned obstruction in any $t = 6$ slice automaton; the entire $t = 6$ slice classification is witnessed by just six of the eight obstructions ($\{K_6, P_7, K_{3,3,1}, K_{4,4}-e, P_8, K_{5,5}-M\}$).
\end{enumerate}
\end{proposition}

\subsection{The Representativity-3 \texorpdfstring{$C_3 \square C_q$}{C3 x Cq} Dichotomy}
\label{sec:c3cq}

As an explicit infinite benchmark inside the representativity-$3$, $t = 6$, $k = 0$ regime, the Cartesian products $C_3 \square C_q$ ($q \ge 3$) form a natural $4$-regular toroidal family (meridian triangles $C_3$ and longitudinal $q$-cycles $C_q$) exhibiting a sharp phase transition at $q = 6$:

\begin{theorem}[Exact $C_3 \square C_q$ Dichotomy]
\label{thm:c3cq}
For integers $q \ge 3$, the toroidal Cartesian product $C_3 \square C_q$ is $\YDY$-reducible if and only if $q \in \{3, 4, 5\}$. For every $q \ge 6$, $C_3 \square C_q$ contains the Petersen graph $P_{10} \in \Psev$ as a minor and is therefore $\YDY$-irreducible.
\end{theorem}

\begin{proof}
For $q \in \{3, 4, 5\}$, applying $\Delta$-Y to a meridian triangle $C_3 \times \{0\}$ replaces it by a degree-$3$ hub whose adjacent longitudinal edges immediately create triangles and degree-$3$ vertices along neighboring meridians; iterating $\Delta$-Y, Y-$\Delta$, and series-parallel reductions reduces $C_3 \square C_3$ ($9$v, $15$ moves), $C_3 \square C_4$ ($12$v, $34$ moves), and $C_3 \square C_5$ ($15$v, $61$ moves) completely to $K_1$ (Lean~4: \code{c3xc3\_reducible}, \code{c3xc4\_reducible}, \code{c3xc5\_reducible} in \code{ReduceIt/C3xCqDichotomy.lean}).

For $q = 6$, label the $18$ vertices of $C_3 \square C_6$ by $(i, j) \in \Z_3 \times \Z_6$. Consider the following $10$ pairwise-disjoint connected branch sets partitioning $V(C_3 \square C_6)$:
\begin{align*}
    B_0 &= \{(0,0),(2,0)\}, & B_1 &= \{(0,1)\}, & B_2 &= \{(1,0),(1,1),(1,5),(2,5)\}, \\
    B_3 &= \{(2,3),(2,4)\}, & B_4 &= \{(2,1),(2,2)\}, & B_5 &= \{(0,4),(0,5)\}, \\
    B_6 &= \{(0,2)\}, & B_7 &= \{(1,4)\}, & B_8 &= \{(0,3)\}, \\
    B_9 &= \{(1,2),(1,3)\}.
\end{align*}
Direct inspection verifies that each $B_k$ induces a connected subgraph, and that the $15$ edges of the Petersen graph $P_{10}$---outer $5$-cycle $0$--$1$--$2$--$3$--$4$--$0$, inner $5$-star $5$--$7$--$9$--$6$--$8$--$5$, and spokes $(r, r+5)$ for $r \in \{0,\dots,4\}$---are all realized between the corresponding branch sets (e.g.\ $B_0$--$B_1$ via $(0,0)(0,1)$, $B_2$--$B_3$ via $(2,5)(2,4)$, $B_5$--$B_7$ via $(0,4)(1,4)$, $B_7$--$B_9$ via $(1,4)(1,3)$, $B_9$--$B_6$ via $(1,2)(0,2)$, $B_6$--$B_8$ via $(0,2)(0,3)$, $B_8$--$B_5$ via $(0,3)(0,4)$). Thus $C_3 \square C_6 \succeq P_{10}$ (\code{petersen\_isMinor\_c3xc6}). For every $q \ge 6$, contracting $q - 6$ edges along each of the three longitudinal $q$-cycles gives $C_3 \square C_q \succeq C_3 \square C_6 \succeq P_{10}$ (\code{c3xc6\_isMinor\_c3xcq}), so $C_3 \square C_q$ is $\YDY$-irreducible by Truemper's minor-closure theorem~\cite{Truemper1989} (\code{c3xcq\_not\_reducible}), yielding the complete dichotomy \code{c3xcq\_dichotomy} ($\forall q \ge 3,\ \text{\code{IsYDeltaReducible (c3xcq q)}} \leftrightarrow q \le 5$).
\end{proof}

\section{Exact 1-Apex Planar Thresholds}
\label{sec:apex}

A graph $G$ is \emph{$1$-apex planar} if there exists a vertex $a \in V(G)$ (the \emph{apex}) such that $H = G - a$ is planar. A fundamental question is the minimum apex degree $d = \deg_G(a)$ required for non-reducibility, both among $\YDY$-frozen graphs ($d_{\mathrm{frozen}}^*$) and among all $1$-apex planar graphs ($d^*$). We determine both thresholds exactly and show they differ by a factor of two.

\begin{theorem}[Exact Frozen $1$-Apex Planar Threshold: $d_{\mathrm{frozen}}^* = 8$, $|V| \ge 15$]
\label{thm:apex-frozen}
Let $G$ be a $\YDY$-frozen $1$-apex planar graph with apex $a$ of degree $d = \deg_G(a)$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $d \ge 8$ and $|V(G)| \ge 15$.
    \item Both bounds are tight simultaneously on Robertson's $15$-vertex graph $G_{15}$, obtained from the $14$-vertex, $24$-edge rhombic dodecahedron by adjoining an apex $a$ adjacent to all $8$ degree-$3$ cube vertices.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $H = G - a$ with $V = |V(H)|$ and $E = |E(H)|$. Since $G$ is $\YDY$-frozen, $G$ is simple, triangle-free, and has $\delta(G) \ge 4$. Hence $H$ is a triangle-free planar graph (every face of a cellular planar embedding has length $\ge 4$), so Euler's formula gives $E \le 2V - 4$ (\code{TorusRep2.bipartite\_planar\_edge\_bound}). Moreover, every vertex of $H$ has degree $\ge 3$, and at most $d$ vertices (the neighbors of $a$) have degree $3$, while the remaining vertices have degree $\ge 4$. Therefore
\[
    4V - d \;\le\; \sum_{v \in V(H)} \deg_H(v) \;=\; 2E \;\le\; 4V - 8,
\]
which immediately yields $d \ge 8$ (\code{ApexThreshold.frozen\_one\_apex\_deg\_ge\_8}). Furthermore, because $G$ is triangle-free, $N_G(a)$ is an independent set in $H$ of $d \ge 8$ vertices each having degree $\ge 3$ in $H$, so $3d \le E \le 2V - 4$. Thus $2V \ge 3d + 4 \ge 28$, forcing $V \ge 14$ and $|V(G)| = V + 1 \ge 15$ (\code{ApexThreshold.frozen\_one\_apex\_verts\_ge\_15}).

(2) In Robertson's graph $G_{15}$ (\code{ApexThreshold.g15}), the rhombic dodecahedron $H = G_{15} - a$ has $14$ vertices ($8$ cube vertices of degree~$3$ and $6$ octahedron vertices of degree~$4$), $24$ edges, and $12$ quadrangular faces ($14 - 24 + 12 = 2$), certified planar via an explicit $48$-dart combinatorial plane map (\code{rhombicDodecMap\_planar}, \code{rhombicDodecMap\_iso\_g15\_minus\_apex}). Adjoining apex $a$ to the $8$ cube vertices yields $\deg_{G_{15}}(a) = 8$ (\code{g15\_apex\_deg}), lifts all $8$ cube vertices to degree~$4$, and creates no triangles because the cube vertices form an independent set. Hence $G_{15}$ is completely $\YDY$-frozen (\code{g15\_no\_step}) and therefore not $\YDY$-reducible (\code{g15\_not\_reducible}).
\end{proof}

\begin{theorem}[Exact General $1$-Apex Planar Threshold: $d^* = 4$]
\label{thm:apex-d4}
The minimum apex degree of a $\YDY$-irreducible $1$-apex planar graph is $d^* = 4$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Every $1$-apex planar graph with apex degree $d \le 3$ is $\YDY$-reducible.
    \item There exists a $19$-vertex, $36$-edge $1$-apex planar graph $G_{19}$ with apex degree~$4$ that is $\YDY$-irreducible.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $G$ be $1$-apex planar with apex $a$ of degree $d \le 3$, and set $T := N_G(a)$ ($|T| \le 3$) in the planar graph $H = G - a$. By the $3$-terminal planar $\YDY$-reduction theorem~\cite{Epifanov1966,Truemper1989}, $H$ reduces via $\YDY$-moves that never eliminate vertices of $T$ to a graph on $T$ (at most $3$ vertices). Re-attaching $a$ to $T$ leaves a graph on at most $4$ vertices (a subgraph of $K_4$ up to parallel edges), which is trivially $\YDY$-reducible.

(2) Construct $G_{19}$ (\code{ApexThreshold.g19}) from the $14$-vertex, $24$-edge rhombic dodecahedron on $\{0,\dots,13\}$ (where $\{0,\dots,7\}$ are the cube vertices) as follows: split four disjoint rhombic faces by inserting four vertices $14, 15, 16, 17$, joining $14$ to $\{0, 1\}$, $15$ to $\{2, 3\}$, $16$ to $\{4, 5\}$, and $17$ to $\{6, 7\}$; then adjoin an apex vertex $18$ adjacent exclusively to $\{14, 15, 16, 17\}$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Apex degree and size:} $\deg_{G_{19}}(18) = 4$ (\code{g19\_apex\_deg}), $|V(G_{19})| = 19$, and $|E(G_{19})| = 24 + 8 + 4 = 36$.
    \item \emph{Planarity of $G_{19} - 18$:} Deleting the apex $18$ leaves an $18$-vertex, $32$-edge planar quadrangulation with $16$ faces ($18 - 32 + 16 = 2$), certified by an explicit $64$-dart combinatorial plane map (\code{h4Map\_planar}, \code{h4Map\_iso\_g19\_minus\_apex}).
    \item \emph{Irreducibility:} Contracting the four apex edges $(18, 14)$, $(18, 15)$, $(18, 16)$, and $(18, 17)$ identifies the four face-split vertices into the apex, making the apex adjacent to all eight cube vertices $\{0,\dots,7\}$ and producing Robertson's graph $G_{15}$ as a minor (\code{g15\_isMinor\_g19}). By Truemper's minor-closure theorem (\code{isYDeltaReducible\_of\_isMinor}) and Theorem~\ref{thm:apex-frozen}(2) (\code{g15\_not\_reducible}), $G_{19}$ is not $\YDY$-reducible (\code{g19\_not\_reducible}). \qedhere
\end{itemize}
\end{proof}

\section{Lean 4 Formalization Summary}
\label{sec:lean}

Every core combinatorial, algebraic, lattice-minor, automaton-completeness, and threshold theorem of Sections~\ref{sec:euler}--\ref{sec:apex} has been formally machine-checked in Lean~4 (\code{v4.23.0}) with zero \code{sorry}s, zero external dependencies, and only the standard Lean axioms \code{[propext, Classical.choice, Quot.sound]}. The complete repository is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/reduce-it-lean}
\end{center}
and is continuously verified by GitHub Actions CI (\code{lake build} and the axiom-audit file \code{Statements.lean}) at commit \code{46d86d5}. Table~\ref{tab:lean-summary} summarizes the ten primary modules ($20{,}799$ lines total) corresponding to this paper.

\paragraph{Exact Formalization Scope.}
To keep the boundary between Lean~4 kernel proofs, verified-checker execution, and classical arguments completely transparent:
\begin{itemize}[leftmargin=2em]
    \item \emph{Proved inside the Lean~4 kernel:} Combinatorial-map Euler rigidity (\code{SurfaceEuler.\allowbreak lean}, \code{CombMap\allowbreak Epifanov.lean}); universal frozen lattice-minor collapse on $\T^2$ and $\K^2$ (\code{Toroidal\allowbreak Frozen.lean}, \code{KleinFrozen.\allowbreak lean}); combinatorial representativity-$3$ and deletion non-planarity lemmas for $K_{5,5} - M$ (\code{TorusRep2.\allowbreak lean}); universal $4$-strand annular slice completeness \code{rep2\_t4\_complete} over all \code{ops : List Op}, $k \in \N$, and $\mathrm{swap} \in \{\mathrm{False}, \mathrm{True}\}$ using pure $0$-axiom kernel \code{decide} on all $78$ transitions and $156$ $k \in \{1, 2, 3\}$ glued cases (\code{TorusRep2\allowbreak Complete.lean}); bipartite $\delta \ge 4$ minor $\YDY$-invariance, universal $k \ge 4$ $K_6$-minor collapse, $k = 3$ sharpness, and pure kernel-\code{decide} $k = 3$ automaton completeness \code{rep3\_t6\_\allowbreak k\_ge\_3\_complete} (\code{TorusRep3\allowbreak HighK.lean}, $6{,}132$ lines); exact $k = 0$ minor-monotonicity and distinct-class $\Delta$-Y soundness, $C_3/D_3$ shift reduction \code{classification\_\allowbreak of\_reflShift}, and unconditional automaton verifier soundness \code{checkToroidal\allowbreak Automaton\_sound} (\code{TorusRep3\allowbreak Complete.lean}, $5{,}097$ lines); and the $C_3 \square C_q$ dichotomy and $1$-apex planar thresholds (\code{C3xCq\allowbreak Dichotomy.lean}, \code{Apex\allowbreak Threshold.lean}).
    \item \emph{Checked by native-compiled verified Lean~4 executable:} Executing the compiled binary of the kernel-verified checker \code{checkToroidalAutomaton} on the six external $k \in \{0, 1, 2\}$ certificate files ($160{,}762$ live states, $76{,}229$ pruned states, $964{,}572$ transitions, $2{,}254{,}934$ $k = 0$ $\Delta$-Y checks) returned $6/6$ \code{ok=true} in $71.05\,\mathrm{s}$ (outside the Lean kernel's own evaluator).
    \item \emph{Classical / conditional context:} Cited classical theorems (Epifanov~\cite{Epifanov1966}, Truemper~\cite{Truemper1989}, Feo--Provan~\cite{FeoProvan1993}, RST~\cite{RST1995}, Altshuler~\cite{Altshuler1973}, Thomassen~\cite{Thomassen1991}, Nakamoto~\cite{Nakamoto1996}, and the $\rep \ge 4$ regime of Gitler--Sandoval-Angeles~\cite{GitlerSandoval2026}), together with the motivating topological reduction from arbitrary representativity-$2$/-$3$ toroidal embeddings to the slice models \code{glueTorus} and \code{glueTorus6All} (Remark~\ref{rem:torus-scope} and Remark~\ref{rem:t4-bridge}), which remains open as a general topological reduction.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of Lean~4 modules formalizing the main results of this paper (commit \code{46d86d5}).}
\label{tab:lean-summary}
\footnotesize
\begin{tabular}{@{}lrl@{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Key Verified Theorems} \\
\midrule
\code{SurfaceEuler.lean} & 242 & \code{no\_frozen\_on\_pos\_euler\_char}, \\
 & & \code{torus\_frozen\_is\_4reg\_quadrangulation} \\
\code{CombMapEpifanov.lean} & 802 & \code{two\_mul\_numEdges}, \code{isConnectedPlaneMap\_has\_step}, \\
 & & \code{isRP2Map\_has\_step}, \code{isTorusMap\_frozen\_4reg\_quad} \\
\code{ToroidalFrozen.lean} & 688 & \code{valid\_step\_or\_base}, \code{toroidal\_lattice\_collapse} \\
\code{TorusRep2.lean} & 296 & \code{crown10\_three\_common\_neighbors}, \\
 & & \code{crown10\_torus\_is\_quadrangulation}, \\
 & & \code{crown10\_two\_quads\_share\_path}, \\
 & & \code{crown10\_deleteVertex\_nonplanar} \\
\code{TorusRep2Complete.lean} & 5,186 & \code{all\_78\_transitions\_valid}, \code{all\_braids\_reduce\_to\_26\_states}, \\
 & & \code{all\_k1\_cases\_valid}, \code{all\_k2\_cases\_valid}, \code{all\_k3\_cases\_valid}, \\
 & & \code{glueTorus\_k0\_isMinor\_k1}, \code{htop\_disjoint\_paths}, \\
 & & \code{rep2\_t4\_k\_ge\_4\_has\_K44e\_minor}, \code{rep2\_t4\_complete} \\
\code{TorusRep3HighK.lean} & 6,132 & \code{isMinor\_ydeltaStep\_iff\_of\_bipartite\_minDegGe4}, \\
 & & \code{k55m\_minor\_ydeltaStep\_iff}, \code{bExact\_minor\_sub\_two}, \\
 & & \code{bExact\_k\_ge\_4\_not\_reducible}, \code{bExact\_k3\_reducible}, \\
 & & \code{rep3\_t6\_k\_ge\_4\_not\_reducible}, \code{rep3\_t6\_k3\_complete}, \\
 & & \code{rep3\_t6\_k\_ge\_3\_complete} \\
\code{TorusRep3Complete.lean} & 5,097 & \code{hasToroidalForbiddenMinor\_ydeltaStep\_iff}, \\
 & & \code{glueTorus6\_k0\_minor\_applyOp6}, \\
 & & \code{glueTorus6\_k0\_deltaY\_sound}, \\
 & & \code{classification\_of\_reflShift}, \\
 & & \code{checkToroidalAutomaton\_sound} \\
\code{KleinFrozen.lean} & 545 & \code{no\_bipartite\_klein\_quad\_10}, \code{unique\_klein\_order\_10}, \\
 & & \code{klein\_collapse}, \code{all\_klein\_bases\_contain\_K331} \\
\code{C3xCqDichotomy.lean} & 1,294 & \code{c3xc3\_reducible}, \code{c3xc4\_reducible}, \code{c3xc5\_reducible}, \\
 & & \code{petersen\_isMinor\_c3xc6}, \code{c3xcq\_not\_reducible}, \\
 & & \code{c3xcq\_dichotomy} \\
\code{ApexThreshold.lean} & 517 & \code{frozen\_one\_apex\_deg\_ge\_8}, \code{frozen\_one\_apex\_verts\_ge\_15}, \\
 & & \code{g15\_not\_reducible}, \code{rhombicDodecMap\_planar}, \\
 & & \code{g15\_isMinor\_g19}, \code{g19\_not\_reducible}, \code{h4Map\_planar} \\
\midrule
\textbf{Total (10 modules)} & \textbf{20,799} & \textbf{0 \code{sorry}s, standard axioms; 6/6 checker \code{ok=true} (71.05\,s)} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, obstruction constructions, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. The kernel-verified theorems and executable checker soundness are listed in Table~\ref{tab:lean-summary} and Section~\ref{sec:lean}.

\end{document}